\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\NN}{\mathbb N}
\title{Floor dominance does not imply weak submajorization for type-$A$ root heights}
\author{Daniel Cahill\thanks{Research portfolio: \url{https://daniel-cahill.drakokorian.chatgpt.site/}. ORCID: \href{https://orcid.org/0009-0009-0829-9389}{0009-0009-0829-9389}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Shachar asked whether pointwise dominance of the floor-counting functions of type-$A$ positive root-height multisets forces weak submajorization in higher rank. We construct a counterexample in type $A_{84}$ using strictly positive integer gaps. The construction starts with Shachar's earlier counterexample for unrestricted multisets, adds three shared centers to obtain a second floor comparison, amplifies the original submajorization defect using repeated anchors, and separates all points integrally. An exact finite certificate establishes the two small comparisons; the remainder of the proof holds for every real threshold. The complete result is verified in Lean 4.
\end{abstract}

\section{The question}
For a positive real gap vector $x=(x_1,\ldots,x_r)$, let
\[
 G(x)=\bigl\{x_i+x_{i+1}+\cdots+x_j:1\leq i\leq j\leq r\bigr\}
\]
be a multiset, including all multiplicities. This is the type-$A_r$ positive root-height locus. For a finite multiset $H$ of nonnegative numbers define
\[
 N_H(t)=\sum_{h\in H}\lfloor h/t\rfloor\quad(t>0),\qquad
 E_H(c)=\sum_{h\in H}(h-c)_+.
\]
Write $H\succeq_w K$ when every descending prefix sum of $H$ is at least the corresponding prefix sum of $K$, for multisets of equal cardinality. Shachar \cite[Section 8(2)]{Shachar} asks whether $N_{G(x)}\geq N_{G(y)}$ pointwise implies $G(x)\succeq_w G(y)$ in type $A_r$ for $r\geq4$, or whether a counterexample occurs inside the root-height locus at a finite rank. His Proposition A.1 proves the implication for all positive real rank-three gap vectors; Lemma 3.4(iii) establishes its failure for general five-element multisets. We retain that earlier generic counterexample as an essential ingredient and establish the additional root-height constraint.

\begin{theorem}\label{main}
There are positive integer gap vectors $x,y$ of length $84$ such that
\[
 N_{G(x)}(t)\geq N_{G(y)}(t)\qquad\text{for every real }t>0,
 \qquad G(x)\not\succeq_w G(y).
\]
In particular, the proposed implication on the type-$A$ root-height locus does not persist in all higher ranks.
\end{theorem}

No minimal-rank assertion is made.

\section{Two small floor comparisons}
For an indexed finite list $Z$ of real points, let $D(Z)$ be the multiset of absolute pairwise differences, one for each pair of distinct indices. Coincident points may occur temporarily. Put
\begin{align*}
 A&=(30,30,50,75,180),&
 B&=(1,36,60,90,150),\\
 C&=(76,109,139).
\end{align*}
The pair $A,B$ is precisely Shachar's earlier example (reordered). The list $C$ is an additional common set of centers. Write $D_A=D(A\mathbin{\|}C)$ and $D_B=D(B\mathbin{\|}C)$, where $\|$ denotes concatenation. Their sorted lists are
\begin{align*}
D_A=(&0,1,20,20,25,26,30,33,34,41,45,45,46,46,\\
     &59,63,64,71,79,79,89,104,105,109,109,130,150,150),\\
D_B=(&11,14,16,19,24,30,30,33,35,40,41,49,49,54,\\
     &59,60,63,73,74,75,79,89,90,103,108,114,138,149).
\end{align*}
\begin{lemma}\label{small}
For every real $t>0$,
\[
 N_A(t)\geq N_B(t),\qquad N_{D_A}(t)\geq N_{D_B}(t).
\]
Furthermore
\[
 E_A(30)-E_B(30)=-1,\qquad E_{D_A}(30)-E_{D_B}(30)=76.
\]
\end{lemma}
\begin{proof}
For nonnegative integral heights, put $F_H(z)=\sum_{h\in H}\lfloor hz\rfloor$. For $m\in\NN$ we have
\[
 F_H(z+m)=F_H(z)+m\sum_{h\in H}h.
\]
For a comparison $H,K$ with $\sum H\geq\sum K$, it therefore suffices to check $0\leq z\leq1$. On that interval the right-continuous step functions can jump only at $z=p/q$, where $q>0$ is an entry of $H$ or $K$ and $1\leq p\leq q$. At such a point the comparison is the integer inequality
\[
 \sum_{h\in H}\left\lfloor\frac{hp}{q}\right\rfloor
 -\sum_{h\in K}\left\lfloor\frac{hp}{q}\right\rfloor\geq0.
\]
The finite comparisons on the displayed lists give the following exact data, using distinct reduced breakpoints for the counts:
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
$H,K$ & $\sum H-\sum K$ & Breakpoints & Minimum & Maximum & Zeros\\
\midrule
$A,B$ & 28 & 300 & 0 & 28 & 11\\
$D_A,D_B$ & 54 & 1912 & 0 & 55 & 11\\
\bottomrule
\end{tabular}
\end{center}
For example, the following pseudocode suffices to check either row, without rational arithmetic or root approximation:
\begin{verbatim}
assert sum(H) >= sum(K)
for q in sorted(set(H + K)):
    for p in range(1, q + 1):
        assert sum(h*p//q for h in H) >= sum(h*p//q for h in K)
\end{verbatim}
Here $q=0$ gives no iterations. A standalone exact checker and a proof-sound kernel version are supplied. Applying the comparisons at $z=1/t$ proves the floor assertions. The positive-part differences follow from finite addition on the lists: $E_A(30)=215$, $E_B(30)=216$, and direct subtraction on $D_A,D_B$ gives 76.
\end{proof}

The finite-breakpoint reduction is also used in Shachar's earlier work. The new small certificate is the second floor comparison, which makes the next construction possible.

\section{An anchored configuration}
Take $K=77$ separately indexed anchors at zero. Let $X^0$ be the sorted list of those anchors followed by the eight centers of $A\mathbin{\|}C$, and $Y^0$ the analogous list for $B\mathbin{\|}C$. Their common length is $N=85$. Anchor-anchor distances are zero, anchor-center distances are $K$ copies of the center lists, and center-center distances are $D_A,D_B$. Hence Lemma~\ref{small} gives
\begin{align}
 N_{D(X^0)}(t)-N_{D(Y^0)}(t)
 &=K(N_A(t)-N_B(t))+N_{D_A}(t)-N_{D_B}(t)\notag\\
 &\geq0\qquad(t>0),\label{basefloor}\\
 E_{D(X^0)}(30)-E_{D(Y^0)}(30)&=-K+76=-1.\label{basedefect}
\end{align}
The repeated anchors are not yet a root-height realization. We now separate all points without sacrificing either inequality.

\section{Integral separation}
Write the entries of each sorted list using zero-based indices $0\leq i<N$ and put $S=205000$. Define
\begin{align}
 X_i&=SX_i^0+i,\
 Y_i&=\begin{cases}
 i,&i<K,\\
 SY_i^0-i+K-1,&i\geq K.
 \end{cases}
\end{align}
Both lists are strictly increasing and integral. For $X$ this follows from weak increase of $X^0$; for $Y$ the anchors increase, its eight other centers are distinct positive integers before scaling, and $S>N-1$. (Equivalently, one can first define $SY_i^0-i$, then reverse the anchors and translate all points by $K-1$.)

For $i<j<K$ the two distances coincide, namely $j-i$. For $i<j$ with $j\geq K$, the difference $X_j-X_i$ is its scaled original distance plus $j-i$, whereas $Y_j-Y_i$ is its scaled original distance minus
\[
 \begin{cases}
 j-K+1+i,&i<K,\\
 j-i,&i\geq K.
 \end{cases}
\]
These correction terms are positive and at most $84$. The latter distance remains nonnegative. Thus the floors of the $X$ distances are at least the floors of the scaled $X^0$ distances at every threshold; the $Y$ floors are at most their scaled counterparts, apart from the anchor terms that cancel exactly. Using \eqref{basefloor} gives
\[
 N_{D(X)}(t)-N_{D(Y)}(t)
 \geq N_{D(X^0)}(t/S)-N_{D(Y^0)}(t/S)\geq0
 \quad(t>0).
\]

The function $h\mapsto(h-c)_+$ is 1-Lipschitz. There are exactly $8K+\binom82=644$ pairs involving at least one of the eight nonanchor centers; the anchor-anchor terms cancel. By \eqref{basedefect} the increase in $E_{D(X)}(30S)-E_{D(Y)}(30S)$ is at most twice $84$ per such pair, compared with its scaled original value $-S$. Consequently
\begin{equation}\label{defect}
 E_{D(X)}(30S)-E_{D(Y)}(30S)
 \leq -205000+2\cdot644\cdot84=-96808<0.
\end{equation}
For a list $H$ sorted as $h_1\geq\cdots\geq h_m$, we have
\[
 E_H(c)=\max_{0\leq j\leq m}\left(\sum_{i=1}^{j}h_i-jc\right).
\]
Therefore weak submajorization implies the corresponding positive-part inequality for every threshold $c$. Equation \eqref{defect} proves $D(X)\not\succeq_w D(Y)$.

Finally set $x_i=X_i-X_{i-1}$ and $y_i=Y_i-Y_{i-1}$ for $1\leq i\leq84$. These are positive integer gaps. Every consecutive interval sum telescopes to a pairwise distance; the pairs of point indices $0\leq i-1<j\leq84$ index the interval sums bijectively, including repeated values. Thus $G(x)=D(X)$, $G(y)=D(Y)$ as multisets. This proves Theorem~\ref{main}. For orientation, the supplied exact diagnostic identifies a failing descending prefix of length 560, whose sums are $10\,740\,794\,696$ and $10\,740\,951\,747$, respectively. The proof does not depend on computing that prefix.

\section*{Reproduction and disclosure}
The source archive contains the full Lean 4 development, exact input data, a standalone integer checker, dependency pins, and clean source-only replay instructions. The final statement \texttt{Shachar.full\_literal\_OP2} uses a literal list of all nonempty consecutive intervals, the ordinary integer floor of $h/t$ at every real $t>0$, and the descending-prefix definition of weak submajorization. The finite floor checks use natural-integer division in kernel-checked proofs, with a proof of their sufficiency for every real threshold. All perturbation and interval-sum arguments are formalized. The pinned source-only replay uses Lean 4.19.0 at trust level zero; the final theorem depends only on propositional extensionality, classical choice and quotient soundness.

The named author directed the research. OpenAI AI systems assisted with literature screening, discovery, proof development, the finite certificate, formalization and manuscript preparation. Shachar's earlier general five-element counterexample, rank-three theorem and finite-breakpoint method are explicitly credited. The additional shared-center comparison and anchored separation address the root-height constraint; no claim is made that the rank is least possible or that the literature search establishes exhaustive priority.

\end{document}